\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[left=27mm,right=27mm,top=25mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A sharp curve bound for finite Cayley-Bacharach schemes},
 pdfauthor={a1gaoshanlaiyige},pdfsubject={Hilbert functions and projective curves}}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}
\newcommand{\II}{\mathcal I}
\newcommand{\kk}{\Bbbk}
\newcommand{\CB}{\mathrm{CB}}

\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\gr}{\operatorname{gr}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\title{A sharp curve bound for finite\\Cayley--Bacharach schemes}
\author{a1gaoshanlaiyige}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
Let $Z$ be a nonempty finite projective scheme over an algebraically
closed field. For $\ell\ge1$, suppose every form of degree $\ell$ vanishing on any
colength-one subscheme vanishes on $Z$. Write $a+b=\ell+3$ with
$1\le a\le b$. If no pure curve of degree less than $a$ contains $Z$,
then $Z$ has length at least $ab$, with equality precisely for plane
complete intersections of type $(a,b)$. For $a\ge3$, length at most
$ab+a-2$ still forces planarity. The proof uses persistence of a
Hilbert function and a separator argument that excludes embedded
points. At equality a residual scheme detects any common factor of
the two equations. For distinct points the bound answers a question
of Picoco.
\end{abstract}

\section{The curve bound}

Work over an algebraically closed field $\kk$ of arbitrary characteristic.
Let $Z\subset\PP^n$, $n\ge2$, be a nonempty finite scheme of length $d$.
Write $\CB(\ell)$ for the condition
\[
 (I_{Z'})_\ell=(I_Z)_\ell
 \quad\text{for every }Z'\subset Z\text{ of length }d-1,
\]
where $I$ denotes the saturated homogeneous ideal. This quantifier
includes all choices at a fixed support point. A curve here is a pure
one-dimensional closed subscheme. It may be reducible or nonreduced.
All containments are scheme-theoretic.

\begin{theorem}\label{main}
Suppose $\ell\ge1$, $1\le a\le b$ and $a+b=\ell+3$. Let $Z$ satisfy
$\CB(\ell)$. Assume no curve of degree less than $a$ contains $Z$.
\begin{enumerate}
\item The first differences of the Hilbert function of $Z$ dominate
the coefficients of
\[
 (1+z+\cdots+z^{a-1})(1+z+\cdots+z^{b-1}).
\]
In particular $d\ge ab$.
\item Equality holds exactly for complete intersections of degrees
$a,b$ in a plane. Every such complete intersection satisfies the
hypotheses.
\item If $a\ge3$ and $d\le ab+a-2$, then $Z$ spans a plane.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{picoco}
For $\ell\ge1$, let $\Gamma\subset\PP^n$ be a nonempty set of distinct points
satisfying $\CB(\ell)$. For $h\ge2$, if
$|\Gamma|<h(\ell+3-h)$, then $\Gamma$ is contained in a reduced
curve of degree at most $h-1$.
\end{corollary}

\begin{proof}
The inequality forces $h<\ell+3$. Order $h,\ell+3-h$ as $a\le b$.
The first part of Theorem~\ref{main} gives a curve of degree less
than $a$. Taking its reduced support preserves the points and cannot
increase degree. One may add general lines to obtain degree exactly
$h-1$.
\end{proof}

This is the bound asked for in \cite[Question~1.1]{picoco} and
\cite[Question~0.2]{lsu}. See \cite[Theorem~1.13]{ban} for an
asymptotic result. The use of equal successive differences to extract
a curve is motivated by Wang's argument for a different bound
\cite[Lemma~5.6]{wang}. We compare the differences with the diagonals
of an $a$ by $b$ rectangle. In passing to finite schemes the key point
is to rule out every finite-support ideal on the scheme cut out in
low degree.

\section{Separators and persistence}

Choose a linear form $v$ not vanishing on the support of $Z$.
Put $A=H^0(Z,\OO_Z)$ and let $F_i\subset A$ be the image of degree
$i$ forms divided by $v^i$. Set $F_{-1}=0$ and write
\[
 H_i=\dim F_i,\qquad u_i=H_i-H_{i-1}.
\]
The $F_i$ form an increasing multiplicative filtration with union $A$.
A length-one ideal of $A$ is a line in the socle of one local factor,
zero in all the others. Every nonzero ideal contains such a line.
Thus $\CB(\ell)$ says that $F_\ell$ contains no nonzero ideal of $A$.
In particular $H_\ell<d$.

Let $R=\kk[x_0,\ldots,x_n]$. Multiplication by $v$ is injective on
$R/I_Z$, so $(u_i)$ is the Hilbert function of $R/(I_Z,v)$.
Its terms sum to $d$ and are positive through degree $\ell+1$,
since zero in any degree forces zero in all later degrees.
We use Macaulay's growth bound and Gotzmann's persistence theorem
in the forms given in \cite[Theorems~2.6 and 2.11]{mig}. In degree
$q\ge1$, the Macaulay successor of $s$ is $s$ for $1\le s\le q$,
and the successor of $q+1$ is $q+2$.

\begin{lemma}\label{truncate}
For $1\le q\le\ell$ put $J=((I_Z)_{\le q})$ and $Y=\Proj(R/J)$.
\begin{enumerate}
\item If $u_q=u_{q+1}=s$ with $1\le s\le q$, then $Y$ is a curve
of degree $s$ containing $Z$.
\item If $u_q=q+1$ and $u_{q+1}\ge q+2$, then $Y$ is a plane
containing $Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $D=(v=0)$ general, missing the support of $Z$ and containing
no associated point of $Y$, including any embedded associated point.
The $u_i$ are independent of this choice. Write $B=R/(J,v)$.
The truncation gives $\dim B_q=u_q$ and the quotient to $R/(I_Z,v)$
gives $\dim B_{q+1}\ge u_{q+1}$. In both cases growth is maximal.
Since $(J,v)$ is generated in degrees at most $q$, persistence gives
\[
 \dim B_r=\begin{cases}
 s &\text{in (1)},\\
 r+1 &\text{in (2)}
 \end{cases}\qquad (r\ge q).
 \tag{1}
\]
We use regularity of $v$ on $\OO_Y$ only. No saturation assumption
on $J$ is needed.

In (1), $Y$ has dimension one and degree $s$, and $Y\cap D$ has
length $s$. Every finite scheme of length $s$ has surjective evaluation
from degree $s-1$ on. Indeed, after dehomogenizing, the images of
polynomials of degree at most $r$ start in dimension one and increase
until they fill the algebra. Equality at two consecutive steps makes
the earlier space stable under all coordinate functions.

In (2), $Y$ has dimension two and degree one. The hyperplane section
has Hilbert polynomial $r+1$, so it is a line. Its top-dimensional
reduced part is a line by degree one, and the kernel of restriction to
that line has finite support and length zero by the constant term.
Likewise, the reduced surface component of $Y$ is a plane $\Pi$.
In both uses, an integral projective variety of degree one is linear,
by the degree bound in its linear span.

Thus in either case the map $B_r\to H^0(Y\cap D,\OO(r))$ is
surjective for $r\ge q$, and (1) makes it an isomorphism.
Consequently every degree $r$ equation of $Y\cap D$ in $D$ lifts
to $J_r$. The sequence
\[
 0\longrightarrow\II_Y(r-1)\xrightarrow{\ v\ }\II_Y(r)
 \longrightarrow\II_{Y\cap D/D}(r)\longrightarrow0
\]
gives injections $H^1(\II_Y(r-1))\hookrightarrow H^1(\II_Y(r))$
for $r\ge q$. Serre vanishing implies $H^1(\II_Y(q))=0$.

Suppose $\OO_Y$ has a nonzero ideal sheaf $\mathcal T$ of finite
support. If its image in $\OO_Z$ is zero, lift a nonzero section of
$\mathcal T(q)$ to a form of degree $q$ using the vanishing just
proved. This form belongs to $(I_Z)_q=J_q$, so it restricts to zero
on $Y$, a contradiction. Otherwise the image contains a length-one
ideal on $Z$. A generator lifts to a section of $\mathcal T(q)$,
since taking sections is exact on finite support, and then to a form
of degree $q$. Multiplication by $v^{\ell-q}$ gives a forbidden
separator in degree $\ell$. Here we identify twists on $Z$ using $v$.

This excludes all isolated and embedded points in (1). In (2) let
$\mathcal K=\ker(\OO_Y\to\OO_\Pi)$. Restricting to $D$ stays exact
on the left because $v$ is regular on $\OO_\Pi$. Since the section is
the line $\Pi\cap D$, we get $\mathcal K|_D=0$. By Nakayama's lemma
its support misses $D$, hence is finite. The preceding argument forces
$\mathcal K=0$. Finally $J\subset I_Z$ gives $Z\subset Y$ throughout.
\end{proof}

\section{The first differences and equality}

Set $L=\ell+1=a+b-2$. For $0\le i\le L$ define
\[
 m_i=\min\{i+1,a,L+1-i\}.
\]
This counts pairs $(j,k)$ with $0\le j<a$, $0\le k<b$ and $j+k=i$.
In particular $m_i=m_{L-i}$ and $\sum_{i=0}^L m_i=ab$.

\subsection*{The comparison}
If $u_i<m_i$ at any index, then $1\le u_i\le i$. Macaulay's
bound makes all subsequent terms nonincreasing. There are
$L+1-i>u_i$ positive terms from $i$ through $L$, so
\[
 u_q=u_{q+1}=s\quad\text{for some }i\le q\le\ell,
 \qquad 1\le s\le u_i<a.
\]
Lemma~\ref{truncate}(1) produces a curve of degree $s$ through $Z$,
a contradiction. Thus $u_i\ge m_i$, which proves part 1 of
Theorem~\ref{main}.

\subsection*{A residual separator}
Suppose $d=ab$. All differences are equal to $m_i$ through $L$
and vanish thereafter. If $a=1$, then $H_1=2$. A finite subscheme
of length $b$ on a line is a divisor of degree $b$, so in any plane
through that line we have a complete intersection of type $(1,b)$.

Let $a\ge2$. We have $H_1=3$, so $Z$ spans a plane with homogeneous
coordinate ring $S$. Work in that plane and write $I$ for the ideal
of $Z$ there. From the differences,
\[
 \sum_{i\ge0}H_i z^i=\frac{(1-z^a)(1-z^b)}{(1-z)^3}.
\]
Thus $I$ has initial degree $a$ and
$\dim I_b=\dim S_{b-a}+1$. Take $0\ne f\in I_a$ and
$g\in I_b\setminus fS_{b-a}$. This works also for $a=b$.

If $f,g$ have a common factor, take their greatest common divisor
$h$ of degree $c$. Then $1\le c<a$. Let $T$ be the residual scheme
with ideal $I:h$. This ideal is saturated since $I$ is, and $T$ is
nonempty since $h\notin I$. The coprime forms $f/h,g/h$ cut out a
finite complete intersection containing $T$. Evaluation on that
intersection is surjective from degree $(a-c)+(b-c)-2$ on, by the
two-equation Koszul resolution. Since
\[
 (\ell-c)-\big((a-c)+(b-c)-2\big)=c-1\ge0,
\]
evaluation on $T$ in degree $\ell-c$ is surjective as well.

Multiplication by $h$ gives an injection of $\OO_Z$-modules
\[
 \OO_T(\ell-c)\xrightarrow{\ \cdot h\ }\OO_Z(\ell).
\]
Choose a nonzero socle element at one point of $T$, zero elsewhere.
It lifts to a form of degree $\ell-c$. After multiplication by $h$
its image is nonzero and still killed by the local maximal ideal.
This contradicts $\CB(\ell)$. Therefore $f,g$ are coprime. Their
intersection contains $Z$ and has the same length $ab$, hence equals
$Z$.

\subsection*{The converse}
For a plane complete intersection of type $(a,b)$ choose $v$ as
before. The associated graded algebra for the degree filtration is
\[
 \gr_F A \simeq S/(f,g,v).
\]
Indeed, division by $v^i$ identifies the degree $i$ quotient by
$v(S/(f,g))_{i-1}$ with $F_i/F_{i-1}$. The right side is an Artinian
complete intersection in two variables. Its socle is a single line
in degree $L$. To see this, compute the second Tor with the residue
field over $\kk[x,y]$ in two ways. The resolution on the two forms
gives one generator in degree $a+b$, and the Koszul complex on $x,y$
gives the socle shifted up by two.

For any nonzero ideal $U\subset A$ the filtration $U\cap F_i$ makes
$\gr U$ a nonzero homogeneous ideal in $\gr_F A$. It therefore
contains the socle. Thus $U$ cannot be contained in $F_{L-1}$,
which proves $\CB(\ell)$.

Finally suppose a curve $C$ of degree less than $a$ contains this
complete intersection. Project to the plane from a general center
disjoint from $C$ and the plane, using the identity if $n=2$. The
map $\pi$ on $C$ is finite since the hyperplane bundle pulls back
to an ample bundle. The structure sheaf of the scheme-theoretic
image injects into $\pi_*\OO_C$. Any nonzero finite-support submodule
of this algebra would generate a nonzero finite-support ideal,
contradicting purity of $C$. The image is therefore a pure plane curve
and comparison of Hilbert polynomials gives degree at most $\deg C$.
The projection is an isomorphism on the original plane. A pure plane
curve is defined by one equation, which here would have degree less
than the initial degree $a$. This proves part 2.

\section{Planarity beyond the bound}

Assume $a\ge3$. If $Z$ is nonplanar, then
\[
 u_i\ge i+2\qquad (1\le i\le a-2).
 \tag{2}
\]
Indeed, the only other possibility is $u_i=m_i=i+1$. But then
$u_{i+1}\ge m_{i+1}=i+2$ and Lemma~\ref{truncate}(2) gives a
plane. Consequently a nonplanar $Z$ of length at most $ab+a-2$
would have exactly one extra unit at every index in (2), with all
other terms at their lower bounds and no tail beyond $L$.

In particular $u_L=1$ and $H_\ell=d-1$. Choose a functional
$\lambda:A\to\kk$ with kernel $F_\ell$. The pairing
$(x,y)\mapsto\lambda(xy)$ is nondegenerate since its radical is an
ideal contained in $F_\ell$. The spaces $F_j,F_{\ell-j}$ are
orthogonal, so
\[
 H_j+H_{\ell-j}\le d.
\]
Take $j=a-2$, for which $\ell-j=b-1\ge j$. By symmetry of the
$m_i$ the baseline sums through $j$ and through $\ell-j$ add to
$ab$. Both sums contain the full excess in (2), giving
\[
 ab+2(a-2)\le d=ab+a-2.
\]
This contradiction proves planarity. Since $u_1\ge2$, the span is
exactly a plane, as claimed in part 3.

\paragraph{Equality at a single point.}
The ideal $(x^a,y^b)$ in a plane has length $ab$ at one point. The
unique socle monomial after dehomogenizing is $x^{a-1}y^{b-1}$ of
degree $\ell+1$. This illustrates why the condition on subschemes
is useful even for a single support point.

\newpage
\section*{Twelve, thirteen and fourteen points}
Take $(a,b)=(3,4)$, so $\ell=4$. In characteristic zero the grid
$\{1,2,3\}\times\{1,2,3,4\}$ is a plane cubic--quartic intersection.
Its first differences are $1,2,3,3,2,1$, with sum $12$. For a $\CB(4)$
set on no curve of degree at most two, $13$ points still force
planarity, but $14$ need not.

For $a=3$ and any $b\ge3$, the intervening length $3b+1$ occurs
in characteristic zero. Take
\[
 (1:t:t^3)\in\PP^2,\qquad t=1,2,\ldots,3b+1.
\]
A conic cannot contain these points because its six monomials restrict to
distinct powers of degree at most six. A degree $b$ form restricts to
a polynomial of degree at most $3b$ with no term in degree $3b-1$.
Indeed the powers have exponents $i+3j$ with $i+j\le b$.
If the polynomial vanishes at any $3b$ of our parameters without
vanishing identically, it is proportional to the product of the
corresponding linear factors. Their roots have nonzero sum, contrary
to the missing coefficient. Thus these points satisfy $\CB(b)$.

For $a=3$, take $3b+2$ distinct points on a twisted cubic in
$\PP^3$. Here $\ell=b$. A degree $b$ form through any $3b+1$ of
the points contains the twisted cubic, by restriction to $\PP^1$.
No curve of degree at most two can contain these points. The quadrics
through the twisted cubic cut it out, so a general such quadric
misses the generic point of each component of any proposed curve.
Its intersection with that curve has length at most four.
The points span $\PP^3$. Thus for $a=3$ the planarity range cannot
be extended even by one.

\section*{Source and verification}

This paper revises the two Cayley--Bacharach notes in \cite{notes}.
The residual argument replaces the duality proof there. The author
participated in the underlying research and verification. The original
drafts were AI-assisted. OpenAI Codex (GPT-6) prepared the English revision,
residual argument, plane example of length $3b+1$ and verification files.
The \href{https://a1gaoshanlaiyige.github.io/math-research-notes/picoco/}{companion files}
include a Lean 4.26.0 check of the numerical comparison, the residual
degree identity and the count in the planarity argument. The inputs
include the small-value growth bound, exclusion of small plateaus and,
for planarity, the conditional pairing inequality. The geometric
arguments are outside this formalization. This preprint has not undergone
external peer review. No priority claim is made.

\smallskip
{\footnotesize \copyright\ 2026 a1gaoshanlaiyige.
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\end{document}